\documentclass[11pt,a4paper,reqno]{amsart}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage[textwidth=158mm,textheight=243mm,centering]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs}
\usepackage{enumitem,booktabs,microtype,needspace,array,tabularx,graphicx}
\usepackage[dvipsnames]{xcolor}
\usepackage{tikz}
\usetikzlibrary{arrows.meta,calc,positioning,fit,decorations.pathreplacing}
\usepackage{xurl}
\usepackage[colorlinks=true,allcolors=MidnightBlue,bookmarksnumbered=true,pdfstartview=FitH]{hyperref}
\usepackage{bookmark}
\hypersetup{pdfauthor={Eren Ercan},pdftitle={Tensor rank, congruent numbers and the ranks of quadratic twists}}
\microtypesetup{expansion=false}
\setlist{itemsep=2pt,topsep=4pt,leftmargin=2.1em}
\allowdisplaybreaks[2]
\numberwithin{equation}{section}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\theoremstyle{definition}
\newtheorem{question}{Question}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}

\definecolor{ink}{HTML}{175D5D}
\newcommand{\PP}{\mathbb P}\newcommand{\Q}{\mathbb Q}\newcommand{\Z}{\mathbb Z}\newcommand{\OO}{\mathcal O}\newcommand{\rk}{\operatorname{rk}}\newcommand{\im}{\operatorname{im}}\newcommand{\Sym}{\operatorname{Sym}}

\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\Pic}{Pic}
\DeclareMathOperator{\Jac}{Jac}
\DeclareMathOperator{\ord}{ord}
\newcommand{\R}{\mathbb R}
\newcommand{\tr}{\mathsf T}

\title[Tensor rank and quadratic twists]{Tensor rank, congruent numbers and the ranks of quadratic twists}
\author{Eren Ercan}
\email{eren321@gmail.com}
\begin{document}
\begin{abstract}
A seven-entry integral $3\times3\times3$ tensor has rank four over
$\mathbb Q(\sqrt{-n})$ exactly when the squarefree integer $n>1$ is
congruent. Otherwise it has rank five, despite rank four everywhere
locally. Each global rank has density one half. We parametrize and
count the four-term decompositions of smooth determinant cubics.
We give the exact count at every height. Its exponent
is the congruent-number rank. In rank one the first anti-invariant
height gives twice the regulator and satisfies a mean square bound. For every rational elliptic curve,
a single $4\times4\times8$ tensor recovers all quadratic twist ranks
and their Goldfeld statistics. Using the strong Birch and
Swinnerton-Dyer formula, we express each Tate--Shafarevich order
through a decomposition count and the normalized leading $L$-value.
We also give a finite Tunnell test, polynomial-time witness conversions,
rank tests of lengths sixteen and twenty-four and the decomposition
scheme for quadratically defined projective varieties.
\end{abstract}
\maketitle
\tableofcontents

\section{The tensor and the arithmetic question}

For a field $K$, a $3\times3$ matrix $M(x,y,z)$ of linear forms represents a tensor in $(K^3)^*\otimes K^3\otimes K^3$. Its tensor rank is the least number $r$ for which
\begin{equation}\label{eq:rank-definition}
 M(x,y,z)=\sum_{i=1}^{r}\ell_i(x,y,z)u_iv_i^{\tr},
 \qquad u_i,v_i\in K^3,
\end{equation}
with linear forms $\ell_i$ over $K$. In particular, the field of the decomposition coefficients is part of the definition.

For $d\ne0$, consider
\begin{equation}\label{eq:family}
 M_d(x,y,z)=\begin{pmatrix}x&0&y\\0&-z&x\\y&x&-d^2z\end{pmatrix},
 \qquad T_d=[M_d].
\end{equation}
The tensor has seven nonzero coordinates. Its determinant is
\begin{equation}\label{eq:det}
 \det M_d=y^2z-x^3+d^2xz^2,
\end{equation}
so the determinant curve is
\[
 E_d:\quad y^2z=x^3-d^2xz^2.
\]
This cubic is smooth when $\operatorname{char}K\ne2$ and $d\ne0$.

A positive rational number is \emph{congruent} if it is the area of a right triangle with positive rational side lengths.

\begin{theorem}\label{thm:main}
For every $d\in\Q_{>0}$,
\[
 \rank_{\Q}T_d=
 \begin{cases}
 4,&d\text{ is congruent},\\
 5,&d\text{ is not congruent}.
 \end{cases}
\]
For every place $v$ of $\Q$, including the real place,
\[
 \rank_{\Q_v}T_d=4.
\]
These values also equal the minimum lengths of decompositions in which the two matrix factors in every summand coincide, so that $u_i=v_i$ in \eqref{eq:rank-definition}.
\end{theorem}

\begin{corollary}\label{cor:one}
The tensor $T_1$, with seven nonzero coordinates in $\{1,-1\}$, satisfies
\[
 \rank_{\Q}T_1=5,
 \qquad \rank_{\R}T_1=\rank_{\Q_p}T_1=4
 \quad\text{for every prime }p.
\]
\end{corollary}

\begin{theorem}\label{ell:fixed}
Let $T_1$ be the fixed seven-entry tensor in \eqref{eq:family}.
For every squarefree integer $n>1$, put $K_n=\Q(\sqrt{-n})$.
Then
\[
 \rank_{K_n}T_1=\rank_{\Q}T_n=
 \begin{cases}
 4&\text{if $n$ is congruent},\\
 5&\text{otherwise}.
 \end{cases}
\]
Every completion of $K_n$ gives rank four. Thus the same integral
tensor tests every nontrivial positive square class by varying only
an imaginary quadratic field.
\end{theorem}
The choice of sign in $K_n$ controls torsion. The twist by $-n$
is the same curve as the twist by $n$, while a real quadratic field
can acquire halves of nonzero points of order two. The proof is
in Section~\ref{sec:fixed}. The same seven entries determine every
rank $\operatorname{rank}E_n(\Q)$, including ranks greater than one.
The observable is the height exponent of the four-term decompositions
(Corollary~\ref{pencil:all}).

The two global ranks of $T_1$ each occur on half the imaginary
quadratic fields, ordered either by radicand or by absolute
discriminant. The test for rank four is a finite equality of
representation numbers (Theorem~\ref{arith:finite}). For any elliptic
curve over $\Q$, one multiplication tensor records every twist rank,
including the full distribution of rank increments at each finite
cutoff (Theorems~\ref{all:twistranks} and~\ref{arith:moments}).
Counting only decompositions whose points are anti-invariant under
conjugation gives the twist regulator with its exact torsion factor.
In rank one just the first height suffices. Its first level has
$96$ ordered decompositions. Corollary~\ref{heights:sha} recovers
the Tate--Shafarevich order from this height and the leading
$L$-value, and Proposition~\ref{heights:sieve} bounds the mean square of the
normalized product of the height, group order and Tamagawa factors.

The geometric and counting arguments are independent of the analytic
rank theorems. For the finite test, distributions and
Tate--Shafarevich formulas we use the arithmetic results of
\cite{Tunnell,BT,MeanTwists,StrongBSD} with their respective height
and ordering conventions.

For positive integer $d$, the input tensor uses $O(\log d)$ bits. Theorem~\ref{thm:main} places the congruent-number decision problem inside the exact rational rank problem for this seven-coordinate family. Section~\ref{sec:witness} gives the explicit witness conversions and their precise complexity.

Schaefer and \v{S}tefankovi\v{c} prove universality for tensor rank, and Shitov gives reductions from polynomial solvability that work uniformly over extensions of the coefficient domain \cite{SS,Shitov}. Those constructions allow the tensor format to grow. Bhargava and Ho classify nondegenerate $3\times3\times3$ tensor orbits by genus-one curves with line-bundle data \cite{BH}. Section~\ref{sec:general} uses that correspondence to give a criterion for rank four over the original field.

Arithmetic questions about determinantal representations are also closely related. Ishitsuka proves local-global failures for the existence of linear determinantal representations of elliptic curves \cite{Ishitsuka}, while Ishitsuka and Ito prove a local-global principle for symmetric determinantal representations of smooth plane cubics \cite{II}. The matrices \eqref{eq:family} already give symmetric representations over $\Q$; their four-term decomposability imposes the further condition in Theorem~\ref{thm:main}. The same elliptic group controls optimal multiplication algorithms.
Theorem~\ref{thm:frames} identifies their entire scheme.
For curves without a rational point of order two the multiplication
tensor replaces the four lines by evaluation rays. Its decomposition
counts recover the rank of each twist even when the original curve
has positive rank.

\section{Four summands give a complete quadrilateral}

Four lines in a projective plane, with no three concurrent, form a \emph{complete quadrilateral}; its vertices are their six pairwise intersections. These vertices arise directly from any four-term decomposition with smooth determinant.

\begin{lemma}\label{lem:six}
Let $M$ be a $3\times3$ matrix of linear forms over a field $K$, and suppose $C=\{\det M=0\}\subset\PP^2_K$ is a smooth plane cubic. The tensor $[M]$ has rank at least four over every field extension. If its rank over $K$ is four, then $C$ contains the six distinct $K$-rational vertices of a complete quadrilateral.
\end{lemma}

\begin{proof}
A decomposition with at most three terms makes $\det M$ zero or a scalar multiple of a product of three linear forms. A smooth plane cubic excludes both possibilities, also after extension of scalars.

Suppose $M=\sum_{i=1}^4\ell_i u_iv_i^{\tr}$. Let $U,V$ be the $3\times4$ matrices with columns $u_i,v_i$. The Cauchy--Binet formula gives
\begin{equation}\label{eq:cb}
 \det M=\sum_{i=1}^4c_i\prod_{j\ne i}\ell_j,
 \qquad c_i=\det U_{\widehat i}\det V_{\widehat i}.
\end{equation}
Every $\ell_i$ is nonzero, since a zero summand would give rank at most three. Every $c_i$ is nonzero. Otherwise $\ell_i$ divides the determinant, contradicting smoothness. No two forms are proportional, since that also gives a linear factor.

If three zero lines were concurrent, at their intersection at most one summand of $M$ would survive. The matrix would have rank at most one, so every cofactor and hence every first derivative of $\det M$ would vanish. This again contradicts smoothness. The four lines therefore have six distinct $K$-rational intersections. At each intersection two summands vanish, so $M$ has rank at most two there. All six intersections belong to $C$.
\end{proof}

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=1.12, every node/.style={font=\small}]
 \draw[blue!65!black,thick] (-1,-.9)--(-1,2.6) node[above] {$\ell_1=0$};
 \draw[teal!75!black,thick] (-3.25,-.5)--(3.25,-.5) node[right] {$\ell_2=0$};
 \draw[orange!80!black,thick] (-3.2,-.74)--(1.35,2.445) node[above right] {$\ell_3=0$};
 \draw[violet!70!black,thick] (-1.55,2.585)--(3.2,-.74) node[below right] {$\ell_4=0$};
 \foreach \a/\b in {-1/-.5,-1/.8,-1/2.2,-2.857142857/-.5,2.857142857/-.5,0/1.5}
  \filldraw[fill=white,draw=black] (\a,\b) circle (2.5pt);
 \node[below left,fill=white,inner sep=1pt] at (-1,-.5) {$p_{12}$};
 \node[left,fill=white,inner sep=1pt] at (-1,.8) {$p_{13}$};
 \node[right,fill=white,inner sep=1pt] at (-1,2.2) {$p_{14}$};
 \node[above left,fill=white,inner sep=1pt] at (-2.857142857,-.5) {$p_{23}$};
 \node[above right,fill=white,inner sep=1pt] at (2.857142857,-.5) {$p_{24}$};
 \node[above,fill=white,inner sep=1pt] at (0,1.5) {$p_{34}$};
\end{tikzpicture}
\caption{The six vertices forced by a four-term decomposition. Each of the four lines cuts the determinant cubic in its three displayed vertices. The cubic itself is omitted. Opposite vertices will determine the marked two-torsion point in Theorem~\ref{thm:criterion}.}
\label{fig:quadrilateral}
\end{figure}

\section{Explicit four-term and five-term formulas}

\begin{proposition}\label{prop:four}
Let $K$ have characteristic different from two. Suppose
\begin{equation}\label{eq:parameters}
 rr'=-d^2,\qquad m^2=r+r',\qquad m(r-r')\ne0.
\end{equation}
Set $v_a=(0,1,-a)^{\tr}$ and $u_\pm=(1,0,\pm m)^{\tr}$. Then
\begin{equation}\label{eq:four}
 \begin{split}
 M_d={}&\frac{x-rz}{r-r'}v_{r'}v_{r'}^{\tr}
 -\frac{x-r'z}{r-r'}v_rv_r^{\tr}\\
 &+\frac{mx+y}{2m}u_+u_+^{\tr}
 +\frac{mx-y}{2m}u_-u_-^{\tr}.
 \end{split}
\end{equation}
\end{proposition}

\begin{proof}
The first two summands have entries $(2,2)=-z$, $(2,3)=(3,2)=x$, and
\[
 (3,3)=-(r+r')x+rr'z=-m^2x-d^2z.
\]
The last two summands have entries $(1,1)=x$, $(1,3)=(3,1)=y$, and $(3,3)=m^2x$. Every other entry is zero. Their sum is \eqref{eq:family}.
\end{proof}

The identity holds over the whole ring defined by \eqref{eq:parameters}, with the displayed denominators inverted. If $(r,s)$ is an affine point of $E_d$ with $s\ne0$, put
\begin{equation}\label{eq:point-parameters}
 r'=-d^2/r,\qquad m=s/r.
\end{equation}
The curve equation gives both relations in \eqref{eq:parameters}. Over $\Q$, with $d\ne0$, the remaining denominator is
\[
 r-r'=(r^2+d^2)/r\ne0.
\]
Thus every such rational point gives a rational four-term decomposition.

\begin{proposition}\label{prop:five}
Over every field, with $e_1,e_2,e_3$ the standard basis,
\begin{equation}\label{eq:five}
 \begin{split}
 M_d={}&(x-y)e_1e_1^{\tr}+(-z-x)e_2e_2^{\tr}
       +(-d^2z-x-y)e_3e_3^{\tr}\\
 &+x(e_2+e_3)(e_2+e_3)^{\tr}
       +y(e_1+e_3)(e_1+e_3)^{\tr}.
 \end{split}
\end{equation}
In particular, $\rank_KT_d\le5$.
\end{proposition}

\begin{proof}
Expansion gives the three coefficient matrices of \eqref{eq:family}.
\end{proof}

\begin{example}\label{ex:six}
For $d=6$, the point $(r,s)=(12,36)$ gives $r'=-3$, $m=3$. The four forms in \eqref{eq:four} have zero lines
\[
 x-12z=0,\quad x+3z=0,\quad 3x+y=0,\quad 3x-y=0.
\]
Their six vertices on $E_6$ are
\[
 O,\quad(0,0),\quad(12,36),\quad(12,-36),\quad(-3,9),\quad(-3,-9).
\]
The point $(12,36)$ gives the triangle $(3,4,5)$ of area six.
\end{example}

\section{Rational and local ranks}

\subsection{The rational equivalence}

The classical correspondence with right triangles is especially convenient here. For $(r,s)\in E_d(\Q)$ with $s\ne0$, the numbers
\begin{equation}\label{eq:triangle}
 a=\left|\frac{r^2-d^2}{s}\right|,\qquad
 b=\left|\frac{2dr}{s}\right|,\qquad
 c=\left|\frac{r^2+d^2}{s}\right|
\end{equation}
are positive and satisfy $a^2+b^2=c^2$ and $ab/2=d$. Conversely, a triangle $(a,b,c)$ of area $d$ gives
\begin{equation}\label{eq:triangle-point}
 r=\frac{d(c+a)}b,\qquad s=\frac{2d^2(c+a)}{b^2}.
\end{equation}
Substitution using $ab=2d$ and $c^2=a^2+b^2$ proves the curve equation and $s\ne0$. These are witness conversions in both directions; absolute values identify several choices of signs on the elliptic curve.

\begin{proof}[Proof of the rational assertion in Theorem~\ref{thm:main}]
If $d$ is congruent, \eqref{eq:triangle-point} and \eqref{eq:four} give rank at most four, and Lemma~\ref{lem:six} supplies the lower bound.

If $T_d$ has rank four over $\Q$, Lemma~\ref{lem:six} gives six distinct rational points on $E_d$. The only points outside the affine locus $s\ne0$ are
\[
 O,\quad(0,0),\quad(d,0),\quad(-d,0).
\]
At least one of the six points therefore supplies a triangle through \eqref{eq:triangle}. This proves the equivalence. If $d$ is not congruent, the rank is at least five, while Proposition~\ref{prop:five} attains five. Both upper bounds use equal matrix factors in each summand, which also proves the assertion about partially symmetric decompositions.
\end{proof}

\subsection{Every completion has rank four}

\begin{proof}[Proof of the local assertion in Theorem~\ref{thm:main}]
Let $K=\R$ or $\Q_p$. In the projective chart $y=1$, write $x=u$ and $z=w$. The equation near $O$ is
\[
 w-u^3+d^2uw^2=0.
\]
Its derivative with respect to $w$ at $(0,0)$ equals one. The real or $p$-adic implicit-function theorem gives infinitely many $K$-points near $O$. This argument also applies at $p=2$.

Choose an affine point $(r,s)$ outside the finite loci $s=0$ and $r^2+d^2=0$. Equations~\eqref{eq:point-parameters} and \eqref{eq:four} give rank at most four. Lemma~\ref{lem:six} gives equality.
\end{proof}

For $d=1$ the local parameters can also be displayed directly. Over $\R$, take $m=1$ and $r,r'=(1\pm\sqrt5)/2$. Over $\Q_p$, take
\[
 m=p^{-1},\quad
 \Delta=p^{-2}\sqrt{1+4p^4},\quad
 r=(m^2+\Delta)/2,\quad r'=(m^2-\Delta)/2.
\]
The square root exists by Hensel's lemma for odd $p$. For $p=2$, its argument is $65\equiv1\pmod8$, which is a square in $\Q_2$. These values satisfy \eqref{eq:parameters}.

\subsection{The parameter-one example}

\begin{proof}[Proof of Corollary~\ref{cor:one}]
We recall Fermat's descent. Suppose an integer right triangle has nonzero square area, and choose one with least hypotenuse. Dividing out a common factor preserves the property that its area is a rational square; because that area is an integer, it is an integer square. We may therefore assume the triangle is primitive.

Its legs are $2mn$ and $m^2-n^2$, where $m>n>0$ are coprime and of opposite parity. The area is $mn(m+n)(m-n)$. These four positive factors are pairwise coprime, so each is a square. Write
\[
 m=r^2,\quad n=s^2,\quad m+n=t^2,\quad m-n=u^2.
\]
Both $t$ and $u$ are odd, and
\[
 \left(\frac{t+u}{2}\right)^2+
 \left(\frac{t-u}{2}\right)^2=r^2.
\]
This is an integer right triangle of area $s^2/4$. Since $t^2-u^2=2s^2$ is divisible by eight, $s$ is even and the area is an integer square. Its hypotenuse $r$ is smaller than the original hypotenuse $m^2+n^2$, contradicting minimality.

A rational right triangle of area one would scale to an integer right triangle with square area. Thus one is not congruent, and Theorem~\ref{thm:main} gives the stated ranks.
\end{proof}

The curve $E_1$ itself has rational points. The obstruction concerns its open subset with $s\ne0$, or equivalently the required tensor decompositions.

\section{One tensor over imaginary quadratic fields}\label{sec:fixed}
\begin{proof}[Proof of Theorem~\ref{ell:fixed}]
Put $E=E_1$ and $K=K_n$. We first show that
\[
 E(K)_{\rm tors}=\{O,(0,0),(1,0),(-1,0)\}.
\]
At $p=3,7$, the character sum for $x^3-x$ vanishes by pairing
$x$ with $-x$. Thus the Frobenius trace is zero, and over
$\mathbb F_{p^2}$ the point count is $(p+1)^2$. For any odd prime
$\ell$, choose one of $3,7$ distinct from $\ell$. Reduction at a
place over that prime injects the $\ell$-primary torsion into a
group of order dividing $(p+1)^2$, a power of two.

For a root $e$ of $f(x)=x^3-x$, let $e',e''$ be the other roots.
If a point doubles to $(e,0)$, the tangent through $(e,0)$ has
equation $y=m(x-e)$. Removing $x-e$ from the intersection equation
shows that $(x-e')(x-e'')-m^2(x-e)$ has a double root $u$.
At $x=e'$ and $x=e''$ this gives
\[
 m^2(e-e')=(e'-u)^2,\qquad m^2(e-e'')=(e''-u)^2 .
\]
Here $m\ne0$. Thus both differences must be squares in $K$. For
$e=0,-1$ this would require $-1$ to be a square, and for $e=1$
it would require $2$ to be a square. Neither occurs. This proves
the torsion assertion.

Over $\Q$ the descent in Corollary~\ref{cor:one} gives rank zero
for $E$. On $E(K)\otimes\Q$ the two eigenspaces of conjugation
identify with $E(\Q)\otimes\Q$ and $E_n(\Q)\otimes\Q$,
since the twist by $-n$ has equation $y^2=x^3-n^2x$.
Consequently $E(K)$ consists of just four points when $n$ is
not congruent, and is infinite otherwise. In the former case
Lemma~\ref{lem:six} excludes four terms and Proposition~\ref{prop:five}
gives five. In the latter case choose an affine point $(r,s)$
outside $s(r^2+1)=0$ and use \eqref{eq:point-parameters} and
\eqref{eq:four}. The local equality follows by base change from
$\Q_v$ and the geometric lower bound.
\end{proof}
\section{A criterion for all smooth determinant cubics}\label{sec:general}

Let $K$ have characteristic different from two and three. For a nondegenerate $3\times3\times3$ tensor, the Bhargava--Ho correspondence attaches data $(C,L,P)$: a smooth genus-one curve $C$, an actual degree-three line bundle $L$, and a nonzero degree-zero line-bundle class $P$ defined over $K$ \cite[Theorem~5.1 and Corollary~5.4]{BH}. Here $L$ embeds $C$ as the chosen determinant cubic. The marked class may be taken as the difference between the line bundle pulled back by a kernel map and $L$. Switching kernel conventions replaces $P$ by $-P$.

\begin{theorem}\label{thm:criterion}
Let $T$ have smooth determinant cubic and data $(C,L,P)$ as above. Then $\rank_KT=4$ if and only if $2P=0$ and there are points $A,B,D\in C(K)$ such that
\begin{equation}\label{eq:divisor}
 \OO_C(A+B+D)\cong L
\end{equation}
and the six points
\begin{equation}\label{eq:six-distinct}
 A,\ B,\ D,\ A+P,\ B+P,\ D+P
\end{equation}
are pairwise distinct. Translation uses the natural action of $\Jac(C)$ on $C$.
\end{theorem}

\begin{proof}
Suppose first that $T$ has rank four, and label the vertices from Lemma~\ref{lem:six} by $p_{ij}=\{\ell_i=\ell_j=0\}$. Its four line divisors satisfy
\[
 \sum_{j\ne i}p_{ij}\sim L.
\]
In $\Pic^0(C)$ put
\[
 \alpha=p_{12}-p_{34},\quad
 \beta=p_{13}-p_{24},\quad
 \gamma=p_{14}-p_{23}.
\]
Subtracting the line-divisor relations gives $\beta+\gamma=0$, $\alpha+\gamma=0$, and $\alpha+\beta=0$. Thus $\alpha=\beta=\gamma$ and $2\alpha=0$. The common class is nonzero: two distinct degree-one points on a genus-one curve cannot be linearly equivalent.

We identify this class with $P$. Every three-column minor in the two factor matrices is nonzero by \eqref{eq:cb}. Constant left and right basis changes, and rescaling the four forms, put the pencil into
\begin{equation}\label{eq:normal}
 N=\operatorname{diag}(\ell_1,\ell_2,\ell_3)
       +\ell_4\mathbf1(r_1,r_2,r_3),\qquad r_1r_2r_3\ne0.
\end{equation}
At $p_{i4}$ the right kernel is $e_i$. At $p_{jk}$, for $\{i,j,k\}=\{1,2,3\}$, its $i$th coordinate is zero and its other two coordinates are nonzero. The pullback of $\OO_{\PP^2}(1)$ by the kernel map has degree three \cite[Section~5.1.1]{BH}. The divisor of its $i$th coordinate is consequently
\[
 p_{j4}+p_{k4}+p_{jk}.
\]
Subtracting the divisor $p_{i4}+p_{j4}+p_{k4}$ of $\ell_4$ identifies its degree-zero difference from $L$ with $p_{jk}-p_{i4}=\alpha$. Thus $P=\alpha$, with either sign convention. Taking $A=p_{12}$, $B=p_{13}$, and $D=p_{14}$ proves the necessary conditions.

Conversely suppose \eqref{eq:divisor} and \eqref{eq:six-distinct} hold with $2P=0$. Label
\[
 p_{12}=A,\quad p_{13}=B,\quad p_{14}=D,\qquad
 p_{34}=A+P,\quad p_{24}=B+P,\quad p_{23}=D+P.
\]
Each of the four sums $\sum_{j\ne i}p_{ij}$ is linearly equivalent to $L$, since the additional translations occur twice. The complete degree-three system gives a $K$-line $\ell_i=0$ through each triple. Distinctness of the six points implies that these are four distinct lines with no three concurrent.

Every cubic through the six vertices is a linear combination of the four products $\prod_{j\ne i}\ell_j$. Indeed, restrict a cubic to $\ell_i$, where it vanishes at its three distinct vertices. Its restriction is a scalar multiple of the product of the other three line restrictions. Subtract that multiple of $\prod_{j\ne i}\ell_j$; this subtraction changes no restriction to another line. After four such subtractions the remaining cubic is divisible by four distinct linear forms, and hence is zero.

Write the equation of $C$ as $F=\sum_i c_i\prod_{j\ne i}\ell_j$. Smoothness gives $c_i\ne0$. The matrix \eqref{eq:normal}, with $r_i=c_i/c_4$, has determinant $F/c_4$ and a four-term decomposition. The kernel-divisor calculation just given shows that its marked class is $P$. Its data are therefore $(C,L,P)$. 

It remains to identify $N$ with the given pencil $M$ without changing
the variables of the four lines.
The right kernel maps of $M$ and $N$ on this same curve pull back
$\OO(1)$ to the same degree-three bundle. Each is given by its
complete linear system. Indeed, if the kernel image lay in a line,
a constant column operation would make the first two columns
dependent on the cubic. Their quadratic minors would then vanish
identically, contradicting generic invertibility. Riemann--Roch
now gives completeness. After a constant change of columns the
kernels coincide, so $M\operatorname{adj}(N)$ vanishes on $C$.
Every entry is a scalar multiple of $\det N$, whence $M=UN$
with $U$ constant and invertible. The summands of $N$ therefore give a decomposition of $M$
with exactly the specified lines. Lemma~\ref{lem:six} proves optimality.
\end{proof}

\begin{corollary}\label{cor:counts}
Assume $P$ has order two. The number of rational points gives the following complete alternatives:
\begin{center}
\begin{tabular}{ll}
\toprule
$C(K)$ & Consequence for $\rank_KT$\\
\midrule
Empty or of size at most four & Greater than four\\
Exactly six points & Four exactly when the embedding has a $K$-rational flex\\
At least eight points, or infinite & Four\\
\bottomrule
\end{tabular}
\end{center}
\end{corollary}

\begin{proof}
If $C(K)\ne\varnothing$, choose an origin $O$, let $G=\Jac(C)(K)$, and put $H=G/\langle P\rangle$ and $\delta=[L-3O]$. Theorem~\ref{thm:criterion} asks whether the image of $\delta$ is a sum of three distinct elements of $H$. Chosen lifts have sum $\delta$ or $\delta+P$; changing one lift by $P$ corrects the latter possibility.

If $|H|=m\ge4$ is finite, there are $m(m-1)$ ordered pairs $x\ne y$. For $z=\delta-x-y$, at most $m$ pairs have $z=x$ and at most $m$ have $z=y$. Since $m(m-3)>0$, an admissible triple exists. If $H$ is infinite, fix $x$ and avoid $y=x$, $y=\delta-2x$, and the finite set solving $2y=\delta-x$. Multiplication by two has finite fibers, also on this quotient.

If $|G|=6$, then $G$ is cyclic and $H$ has order three. Its three elements sum to zero, so the condition is $\delta\in\langle P\rangle=3G$. This is equivalent to $L\cong\OO_C(3Q)$ for some $Q\in C(K)$, which is exactly the rational-flex condition. Fewer than three cosets cannot give six distinct points. Translation by $P$ is fixed-point-free, so finite nonempty $C(K)$ has even size and the alternatives exhaust the possibilities.
\end{proof}

\section{Counting every four-term decomposition}

We count ordered summands as tensors, so rescaling individual
factors with product one does not change a decomposition.

\begin{theorem}[The space of decompositions]\label{pencil:parameter}
In Theorem~\ref{thm:criterion} with $2P=0$, ordered four-term
decompositions are in bijection with the ordered triples $(A,B,D)$
in \eqref{eq:divisor} satisfying \eqref{eq:six-distinct}.
If $C(K)$ is finite and nonempty, put $g=|C(K)|$ and let $h$ be the
number of $K$-rational flexes. The exact numbers of ordered and
unordered decompositions are respectively
\[
                   g^2-6g+8h,\qquad \frac{g^2-6g+8h}{24}.
\]
\end{theorem}
\begin{proof}
The proof of Theorem~\ref{thm:criterion} realizes the prescribed
lines with the original pencil, proving surjectivity.

At $p_{jk}$ the column space of $M$ is the span of the two left
vectors with labels outside $\{j,k\}$. For a fixed $i$, intersect
two such planes whose surviving pairs have just $i$ in common.
The three-column minors in \eqref{eq:cb} are nonzero, so this recovers
$[u_i]$. Row spaces recover $[v_i]$ in the same way. The four
matrices $u_iv_i^{\tr}$ are independent. In bases given by the
first three vectors on either side, the first three matrices are
diagonal units and the fourth has no zero entries. Hence their
linear coefficients are unique. This proves injectivity.

In $H=G/\langle P\rangle$ from Corollary~\ref{cor:counts}, put
$m=g/2$. There are $m^2$ triples with prescribed sum. Each of the
three equalities of two entries excludes $m$ triples. Intersections
of two or three equalities all give $3x=\bar\delta$, with $h$
solutions since multiplication by three is invertible on
$\langle P\rangle$. Exactly four lifts of each admissible triple
have the specified sum in $G$. Inclusion--exclusion gives
$4(m^2-3m+2h)$. Distinct lines make the permutation action free.
\end{proof}

Let $E/K$ be an elliptic curve over a number field with a rational
point $W$ of order two. Write
\[
 E:\ y^2=x(x^2+ax+b),\qquad W=(0,0),\qquad
 S_E=\begin{pmatrix}x&0&y\\0&-z&x\\y&x&ax+bz\end{pmatrix}.
\]
This pencil has determinant curve $E$ with origin the flex $O$.
Its right kernel map is $[-yz:x^2:xz]$. These three quadrics have
common divisor $2O+W$ on $E$. At $O$ the orders of $x,z$ in the
chart $y=1$ are $1,3$, and at $W$ the orders of $y,x$ are $1,2$.
The kernel bundle defining the map therefore has class $4O-W$,
so the marked difference from $3O$ is $W-O$ in $\Pic^0(E)$.

Give a four-term decomposition the height
\[
 H=\tfrac12\sum_{i<j}\widehat h(p_{ij})
   =\widehat h(A)+\widehat h(B)+\widehat h(A+B),
\]
where $\widehat h$ is the absolute canonical height for $[O]$.
The second identity uses $D=-A-B$ and invariance under translation
by $W$. The first makes independence of the ordering explicit.

\begin{theorem}[Rank and regulator from a ternary pencil]\label{pencil:height}
Let $D_E(K,X)$ count ordered four-term decompositions of $S_E$ of
height at most $X$. Write $r=\operatorname{rank} E(K)$,
$t=|E(K)_{\rm tors}|$, and let $v_j$ be the volume of the Euclidean
unit ball in dimension $j$. With regulator the determinant of the
Gram matrix of $\widehat h$ on the free lattice, for $r>0$ one has
\[
 D_E(K,X)=\frac{t^2v_{2r}}{3^{r/2}\mathrm{Reg}(E/K)}X^r
                  +O_{E,K}(X^{r-1/2}).
\]
For $r=0$ the count for $X\ge0$ is the finite number in
Theorem~\ref{pencil:parameter}. In all cases
\[
 \lim_{X\to\infty}\frac{\log(1+D_E(K,X))}{\log X}=r .
\]
\end{theorem}
\begin{proof}
On the two free coordinates the height has Gram matrix
$\left(\begin{smallmatrix}2&1\\1&2\end{smallmatrix}\right)\otimes G$,
where $G$ is the height matrix on $E(K)$ \cite{silverman}.
The covolume is $3^{r/2}\det G$. Each lattice point has $t^2$ lifts.
Tiling the ball of radius $\sqrt X$ by fundamental domains costs a
boundary shell of volume $O(X^{r-1/2})$. The excluded pairs satisfy
one of
\[
 A-B\in\{O,W\},\qquad 2A+B\in\{O,W\},\qquad A+2B\in\{O,W\}.
\]
Each condition costs $O(X^{r/2})$ points, within the stated error.
For rank zero every point has height zero.
\end{proof}

\begin{corollary}[All congruent-number ranks from seven entries]\label{pencil:all}
For the fixed tensor $T_1$ write $D(K,X)=D_{E_1}(K,X)$.
For every squarefree $n>1$,
\[
 \operatorname{rank} E_n(\Q)
 =\lim_{X\to\infty}\frac{\log(1+D(K_n,X))}{\log X}.
\]
The same identity holds over $\Q(\sqrt n)$ in place of $K_n$.
Thus for any finite list of such $n$ the entire rank distribution,
including multiplicities, is the distribution of these exponents.
For $T_n$ over $\Q$ the leading constant in positive rank also
determines $\mathrm{Reg}(E_n/\Q)$ without auxiliary torsion data.
\end{corollary}
\begin{proof}
Apply Theorem~\ref{pencil:height} with $a=0$, $b=-1$ and use
the eigenspace calculation in the proof of Theorem~\ref{ell:fixed}. Both signs give
the same rational twist. For the final assertion take $b=-n^2$.
The isomorphism of $E_n$ with $E_1$ over $K_n$ and the torsion
calculation there give $t=4$.
\end{proof}

\subsection{The exact count and the first height}

\begin{theorem}[All height cutoffs]\label{heights:finite}
Let $L=E(K)/E(K)_{\rm tors}$, with quadratic form $q=\widehat h$.
Write $N_L(X)=\#\{u\in L:q(u)\le X\}$ and let $M_L(X)$ count
pairs $(u,v)\in L^2$ with $q(u)+q(v)+q(u+v)\le X$. For every
$X\ge0$,
\[
 D_E(K,X)=t^2M_L(X)-6tN_L(X/6)+8|E(K)[3]|.
\]
For $T_1$ over $K_n$ in positive rank the first height is
$2\min_{u\ne0}q(u)$. If there are $s$ shortest nonzero vectors,
exactly $48s$ ordered decompositions occur at this height.
In rank one there are $96$ ordered and four unordered.
\end{theorem}
\begin{proof}
Each of the three excluded equalities modulo $\langle W\rangle$
in Theorem~\ref{pencil:height} makes the free coordinates of
$(A,B,D)$ a permutation of $(u,u,-2u)$. Its height is $6q(u)$,
and for a specified equality there are $2t$ lifts. Any two
equalities imply the third. Their intersection consists of
triples above a common class killed by three in
$E(K)/\langle W\rangle$. Each class has four lifts of sum zero.
The quotient preserves three-torsion, so inclusion--exclusion
gives the formula.

For $T_1$ we have $t=4$ and the torsion triples contribute zero.
A nonzero triple has at least two nonzero free entries, and the
minimum occurs precisely on permutations of $(0,u,-u)$ with
$u$ shortest. Choose the zero position and the first nonzero
vector in $3s$ ways. All $16$ torsion lifts are admissible.
\end{proof}

\begin{corollary}[When every decomposition is anti-invariant]\label{heights:norm}
For squarefree $n>1$, let $D^-_n(X)$ impose $\sigma P=-P$ on
the six vertices, where $\sigma$ generates $\operatorname{Gal}(K_n/\Q)$.
If some prime $p\mid n$ satisfies $p\equiv3,5\bmod8$, then
\[
                         D^-_n(X)=D(K_n,X)\qquad(X\ge0).
\]
This holds on a set of density one among squarefree $n$. In rank
one write $H_n^-$ and $H_n$ for the respective first heights.
For every such rank-one twist,
\[
 H_n^-=2\operatorname{Reg}(E_n/\Q),\qquad
                  H_n^-/H_n\in\{1,4\},
\]
with the height convention of Theorem~\ref{pencil:height}.
\end{corollary}
\begin{proof}
The trace $P+\sigma P$ belongs to $E_1(\Q)=E_1[2]$. It lies in
the identity component of $E_1(\R)$, since the trace on the
connected complex curve is continuous and sends $O$ to $O$.
The only possible nonzero trace is $(1,0)$. In that case the
addition law, applied to $\sigma P=(1,0)-P$, gives
\[
            (x(P)-1)(\sigma x(P)-1)=2 .
\]
At an odd ramified prime dividing $n$ the norm of a local unit
is a square in the residue field. Here $x(P)-1$ is a local unit
because its norm is, so the displayed equation contradicts
$(2/p)=-1$. The exceptional integers avoid all primes in these
two progressions. They have density zero by the divergence of
the reciprocal prime sums and the Chinese remainder theorem
applied to finite sublists.

In general the anti-invariant subgroup contains both the torsion
and $2E_1(K_n)$. The twist isomorphism identifies it isometrically
with $E_n(\Q)$. Since $W$ is anti-invariant, the same counting
argument applies to this subgroup. In rank one its free lattice
has index one or two, giving the two formulas.
\end{proof}

\section{Witnesses and specialization}\label{sec:witness}

\begin{proposition}\label{prop:complexity}
The map $d\mapsto T_d$ gives a polynomial-time many-one reduction from positive-integer congruent-number decision to rational rank-four decision in format $3\times3\times3$. Given $d>0$ and either a rational right triangle of area $d$ or a rational four-term decomposition of $T_d$, a witness of the other kind can be produced in polynomial time in the total bit length of the supplied input and witness.
\end{proposition}

\begin{proof}
The seven nonzero tensor entries have absolute value at most $d^2$, so the tensor encoding has length $O(\log d)$. Theorem~\ref{thm:main} proves the decision equivalence.

For a triangle witness, use \eqref{eq:triangle-point}, \eqref{eq:point-parameters}, and \eqref{eq:four}. For a four-term decomposition, compute the six line intersections by cross products. Lemma~\ref{lem:six} ensures that one intersection is an affine point $(r,s)$ with $s\ne0$; choose such an intersection and use \eqref{eq:triangle}. Each direction uses a bounded number of rational operations and comparisons. Their bit complexity is polynomial in the bit lengths supplied.
\end{proof}

This statement concerns conversion of given witnesses. It provides no bound polynomial in $\log d$ for the size of a smallest witness. That distinction is relevant to algorithms for exact rational tensor decomposition; field-dependent reconstruction questions are discussed in \cite{BSV}.

\begin{proposition}\label{prop:generic}
Let $k$ be a field of characteristic zero and let $d$ be transcendental over $k$. Then
\[
 \rank_{k(d)}T_d=5.
\]
For rational $q\ne0$,
\[
 \rank_\Q T_{q^2}=5,\qquad \rank_\Q T_{6q^2}=4.
\]
Both displayed sets of positive rational parameters are dense in $\R_{>0}$ and Zariski dense in the parameter line. The geometric rank is four at every nonzero parameter.
\end{proposition}

\begin{proof}
Extend $k(d)$ to $k(t)$ by $d=t^2$. The change $x=t^2X$, $y=t^3Y$ identifies $E_d$ with the constant curve $E_1:Y^2=X^3-X$. Every $k(t)$-point of $E_1$ is constant. Indeed, it defines a rational map $\PP^1_k\dashrightarrow E_1$, which extends by properness; a nonconstant map would contradict Riemann--Hurwitz after extension to an algebraic closure.

For a point descending to $k(d)$, the involution $t\mapsto-t$ fixes $t^2X$ and sends $t^3Y$ to its negative. Thus $Y=0$, apart from the point at infinity. It follows that
\[
 E_d(k(d))=\{O,(0,0),(d,0),(-d,0)\}.
\]
Lemma~\ref{lem:six} excludes rank four, and \eqref{eq:five} gives five.

A triangle of area $q^2$ scales to one of area one, which the descent above excludes. Scaling the $(3,4,5)$ triangle by $|q|$ gives area $6q^2$. Density follows from density of the positive rationals and continuity of squaring. Each set is infinite, hence Zariski dense on a line. Over an algebraically closed field the elliptic curve has infinitely many points, so \eqref{eq:four} and Lemma~\ref{lem:six} give geometric rank four.
\end{proof}

\begin{corollary}\label{cor:constructible}
The set $\{d\in\Q^*:\rank_\Q T_d=4\}$ is not the set of rational points of a Zariski-constructible subset of $\mathbb G_{m,\Q}$.
\end{corollary}

\begin{proof}
A constructible subset of this irreducible curve is finite or contains a cofinite open subset. Proposition~\ref{prop:generic} supplies infinitely many rational parameters of each rank, excluding both possibilities.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[The height of the first decomposition]\label{q:witness}
For every $\varepsilon>0$, does the first height $H_n$ of a
four-term decomposition of $T_1$ over $K_n$ satisfy
\[
                       H_n\ge n^{1/2-\varepsilon}
\]
on a set of relative density one among the squarefree $n>1$
with $\operatorname{rank}E_n(\Q)=1$? By
Corollary~\ref{heights:norm} this is the rank-one congruent-number
case of Le Boudec's height prediction \cite[Conjecture~0]{LeB}.
Together with Proposition~\ref{heights:sieve} it would give
$H_n=n^{1/2+o(1)}$ in relative density.
\end{question}

\section{A finite rank test and exact densities}

For the arithmetic statements in this section, let $n$ be a positive squarefree integer and define the integer representation counts
\begin{align*}
 A_n&=\#\{(a,b,c)\in\Z^3:2a^2+b^2+32c^2=n\},\\
 B_n&=\#\{(a,b,c)\in\Z^3:2a^2+b^2+8c^2=n\},\\
 C_n&=\#\{(a,b,c)\in\Z^3:8a^2+2b^2+64c^2=n\},\\
 D_n&=\#\{(a,b,c)\in\Z^3:8a^2+2b^2+16c^2=n\}.
\end{align*}
Put $\tau_n=2A_n-B_n$ for odd $n$, and $\tau_n=2C_n-D_n$ for even $n$. Tunnell's formula expresses $L(E_n,1)$ as a positive real factor times $\tau_n^2$ \cite{Tunnell}.

\begin{corollary}\label{cor:tunnell}
If $\tau_n\ne0$, then $\rank_\Q T_n=5$. If $\ord_{s=1}L(E_n,s)=1$, then $\rank_\Q T_n=4$.
\end{corollary}

\begin{proof}
Tunnell's unconditional necessary condition for congruence is $\tau_n=0$, so the first assertion follows from Theorem~\ref{thm:main}. Analytic rank one implies Mordell--Weil rank one by the Gross--Zagier--Kolyvagin theorem; see \cite{Wiles}. The classical congruent-number correspondence and Theorem~\ref{thm:main} give the second assertion.
\end{proof}

\begin{theorem}[The finite Tunnell test]\label{arith:finite}
For every positive squarefree $n$,
\begin{equation}\label{eq:known-L}
 \rank_\Q T_n=4
 \quad\Longleftrightarrow\quad
 \tau_n=0
 \quad\Longleftrightarrow\quad L(E_n,1)=0 .
\end{equation}
For $n>1$ this is also the test for $\rank_{K_n}T_1=4$.
In particular every $n\equiv5,6,7\pmod8$ in this family gives rank
four.
\end{theorem}
\begin{proof}
The rank equality in \cite[Theorem~1.1]{StrongBSD} gives
$\ord_{s=1}L(E_n,s)=\operatorname{rank} E_n(\Q)$.
Theorem~\ref{thm:main}, the elliptic criterion for congruence
and Tunnell's formula now give \eqref{eq:known-L}.
Apply Theorem~\ref{ell:fixed} for the fixed tensor.
In the odd classes $5,7$ the first two forms have no
representation modulo eight. In the even class $6$ neither of
the last two forms represents $n$ modulo eight. Thus all the
relevant counts vanish in these three classes.
\end{proof}

\begin{corollary}\label{cor:density}
Among positive squarefree $n\equiv1,2,3\pmod8$, the tensors $T_n$
have rational rank five with relative density one. Among all
positive squarefree $n$, ranks four and five each have density
one half.
\end{corollary}
\begin{proof}
Burungale and Tian give analytic rank zero on a relative-density-one
subset of the first three classes \cite[Theorem~1.2]{BT}.
Apply Corollary~\ref{cor:tunnell} there and
Theorem~\ref{arith:finite} on the other three. The six admissible
squarefree classes modulo eight have equal densities by
M\"obius inversion over odd square divisors.
\end{proof}

\begin{corollary}\label{ell:fixed-density}
On the imaginary quadratic fields $K_n$ the fixed tensor $T_1$ has
rank four everywhere locally. Its global rank is five for a
relative-density-one subset of $n\equiv1,2,3\pmod8$, and both
global ranks have density one half in the full family, ordered
either by $n$ or by absolute discriminant.
\end{corollary}
\begin{proof}
Use Theorem~\ref{ell:fixed} and Corollary~\ref{cor:density}.
The discriminant cutoff $X$ counts $n\le X$ in classes $3,7$ and
$n\le X/4$ in classes $1,2,5,6$. The total weights are equal on
the two triples.
\end{proof}

\section{Elliptic rank and the length of a decomposition}
We now replace the determinant cubic by multiplication on the
curve itself. This removes the restriction on its isomorphism class.
The two indices in $T_{E,d}$ distinguish this tensor from the pencil
$T_d$ in \eqref{eq:family}.

Let $O$ be the origin of an elliptic curve $E/\Q$. Two sections with poles bounded by $8O$
multiply to one with poles bounded by $16O$. The resulting bilinear map is a three-tensor
\[
 T_{E,8}:H^0(E,\OO(8O))\otimes H^0(E,\OO(8O))\longrightarrow H^0(E,\OO(16O)).
\]
Tensor rank over a field is the least number of decomposable three-tensors in a sum for
the given tensor. We allow the two input linear forms in each summand to differ.
\begin{theorem}\label{thm:elliptic}
For every elliptic curve $E/\Q$,
\[
 \rk_{\Q}T_{E,8}=16\quad\Longleftrightarrow\quad \operatorname{rank} E(\Q)>0.
\]
At every place $v$ one has $\rk_{\Q_v}T_{E,8}=16$. Over every extension $K/\Q$, its
ordered sixteen-term decompositions, with each summand regarded as a decomposable tensor,
correspond naturally to the ordered tuples of sixteen distinct $P_i\in E(K)$ satisfying
$\sum_iP_i\ne O$.
\end{theorem}

\begin{center}\small
\begin{tabularx}{\linewidth}{@{}p{.29\linewidth}X@{}}\toprule
Input & What multiplication of sections determines\\\midrule
Quadratically defined $X$ & The embedded scheme $X$ and the entire space of shortest geometric decompositions (Theorem~\ref{thm:frames}).\\
Higher embeddings of $X$ & The Hilbert function of the closure of rational points in the even degrees under consideration, and a scalar-rank criterion for density (Theorem~\ref{thm:density}).\\
$E/\Q$ of rank zero & One $12\times12\times24$ tensor tests positive rank of every nontrivial quadratic twist by scalar extension (Corollary~\ref{cor:quadratic}).\\
$E/\Q$ of positive rank & The growth exponent and leading coefficient for the bounded-height decompositions determine its rank and, given its torsion, its regulator (Theorem~\ref{thm:height}).\\\bottomrule
\end{tabularx}
\end{center}
The tensor is explicit in Weierstrass coordinates. If $E$ has equation $y^2=x^3+Ax+B$,
take the input basis
\[
 1,x,x^2,x^3,x^4,\quad y,xy,x^2y.
\]
The output basis consists of $1,x,\ldots,x^8$ and $y,xy,\ldots,x^6y$. The entries of
$T_{E,8}$ follow by multiplying monomials and substituting for $y^2$. In these bases the
family is affine linear in $A,B$. The entries are integral for integral $A,B$.

Interpolation on algebraic curves is a classical source of bilinear multiplication
algorithms. The Chudnovsky--Chudnovsky method and its extensions use evaluation at places
for multiplication in field extensions and finite algebras \cite{rand12}. Randriambololona
describes symmetric multiplication algorithms for finite-dimensional algebras by quadratic
hulls of codes \cite{rand19}. Here we study the full product space of sections. Its
dimension is a flattening lower bound. Equality forces every summand in an unrestricted
decomposition to come from evaluation on the original variety. That necessity makes the
elliptic rank test possible.

\section{The equality case of the flattening bound}
Let $X\subset\PP(V^*)$ be a geometrically integral projective variety over a field $k$ of
any characteristic, in a nondegenerate embedding. The convention is that $\PP(V^*)$
parametrizes lines in $V^*$. Write $R=\Sym(V)/I_X$ for its homogeneous coordinate ring;
$R_1=V$. The multiplication map
\[
 \mu:V\otimes V\longrightarrow W=R_2
\]
is surjective. Put $m=\dim W$ and view $\mu$ as an element of $V^*\otimes V^*\otimes W$.
Its third flattening identifies $W^*$ with $L=\im\mu^*\subset V^*\otimes V^*$. Thus
$\rk_K\mu\ge m$ for every extension field $K/k$. We assume that the quadrics of $I_X$
define $X$ scheme-theoretically. Every projective variety has such an embedding, as
explained in Section~\ref{sec:dense}.

\begin{theorem}\label{thm:frames}
The projective rank-one matrix locus in $\PP(L)$ is the diagonally embedded $X$, with its
scheme structure. Its projection to the first input factor recovers the given embedded
$X$. The geometric tensor rank is $m$. The ordered decompositions of $\mu$ with $m$
nonzero decomposable summands form the open subscheme
\[
 U=\{(P_1,\ldots,P_m)\in X^m:\text{evaluation in degree two at these points is invertible}\}.
\]
In particular $\rk_K\mu=m$ precisely when the evaluation rays of $X(K)$ span $W^*_K$. The
construction commutes with arbitrary field extension.
\end{theorem}
\begin{proof}
Intersect $\PP(L)$ with the Segre variety $\PP(V^*)\times\PP(V^*)$. Writing Segre
coordinates as $u_iv_j$, the linear equations $u_iv_j=u_jv_i$ cut out the diagonal scheme;
on each affine chart this follows from the equations for the ratios. They belong to the
linear equations of $L$ by commutativity. On this diagonal, the remaining linear equations
restrict exactly to the quadrics in the kernel of $\Sym^2 V\to R_2$.

They define $X$ by hypothesis. This argument uses no division by two. The image in
$\PP(L)$ is the degree-two Veronese embedding of $X$, which spans because a linear
equation on $W^*$ vanishing there is the zero class in $R_2$. Geometric integrality
ensures that its geometric points also span. Choose $m$ such points successively outside
the span of those already chosen.

For a length-$m$ decomposition write its terms as $u_i\otimes v_i\otimes w_i$. The
flattening has image of dimension $m$ contained in the span of the $m$ matrices
$u_i\otimes v_i$. They therefore form a basis of $L$, and their rays lie in the preceding
copy of $X$. The dual coefficients $w_i$ are uniquely determined after a generator of each
ray is chosen. Conversely, a tuple of evaluation rays spanning $L$ gives precisely one
decomposition. On a chart where the generators $b_1,\ldots,b_m$ of the rays are chosen,
its terms correspond under $L\simeq W^*$ to the diagonal terms of
\[
                      \mathrm{id}_{W^*}=\sum_i b_i\otimes b_i^\vee .
\]
Rescaling $b_i$ fixes its term as a tensor.
\begin{center}
\begin{tikzpicture}[x=1cm,y=1cm,every node/.style={font=\small}]
\node (a) at (0,0) {$X^m$};
\node (b) at (8.4,0) {$\PP(W^*)^m$};
\node (c) at (0,-1.45) {$U$};
\node (d) at (8.4,-1.45) {$\{\text{ordered bases of rays}\}$};
\draw[->] (a)--node[above]{degree-two evaluations}(b);
\draw[->] (c)--(a);\draw[->] (d)--(b);
\draw[->,ink] (c)--node[above]{evaluation rays}(d);
\end{tikzpicture}
\end{center}
The square is a pullback. In families a point of a projective factor specifies a line
subbundle locally generated by a nonzero vector. On the open of spanning rays, inversion
of the matrix of these vectors is regular. For the inverse construction from a sum of
simple nonzero tensors, their factors give line subbundles locally. The factor matrices
are a basis of $L$ locally: both coefficient matrices in the factorization of the fixed
full-rank flattening have full rank in each residue field, so the coefficient matrix of
the $w_i$ is invertible locally, and the basis identity follows over the base ring. These
maps glue and are inverse. This proves the scheme assertion and all fieldwise criteria.
\end{proof}

\section{The complete elliptic calculation}
For any elliptic curve over a field of characteristic zero and $d\ge4$, put $T_{E,d}=\mu$
for the complete embedding by $\OO(dO)$. Riemann--Roch gives input dimension $d$. In this
embedding the ideal is generated by $d(d-3)/2$ independent quadrics \cite{fisher}. Hence
the image of degree-two multiplication has dimension $d(d+1)/2-d(d-3)/2=2d$, equal to
$h^0(2dO)$. The right side of Theorem~\ref{thm:frames} is therefore the complete space of
sections $H^0(2dO)$.
\begin{proposition}\label{prop:ellframes}
For any extension $K$ of the ground field, ordered decompositions of $T_{E,d}$ of length
$2d$ are the tuples of $2d$ distinct points of $E(K)$ with nonzero sum.
In particular, writing $m=2d$, one has $\rk_K T_{E,d}=m$ precisely when
\[
 |E(K)|>m\qquad\text{or}\qquad
 |E(K)|=m\ \text{ and }\ E(K)\text{ has a unique element of order two}.
\]
\end{proposition}
\begin{proof}
Coincident points have dependent evaluation rays. For distinct points let $D=\sum_i[P_i]$
be their divisor. The kernel of evaluation is $H^0(2d[O]-D)$. A degree-zero line bundle on
an elliptic curve has a nonzero section precisely when it is trivial. By the
identification $E\simeq\operatorname{Pic}^0(E)$ this says the kernel is nonzero precisely
for $\sum_i P_i=O$. The evaluation map has equal source and target dimensions, so
Theorem~\ref{thm:frames} applies.

Among $m+1$ distinct points at most one omission gives sum zero.
If there are exactly $m$ points, inverse pairs cancel and the sum
is that of the $\mathbb F_2$-space $E(K)[2]$. This is nonzero
precisely in dimension one.
\end{proof}
\begin{proof}[Proof of Theorem~\ref{thm:elliptic}]
By Mazur's theorem \cite{mazur}, a finite $E(\Q)$ has at most
sixteen points, with equality only for $\Z/2\times\Z/8$.
This group has three elements of order two.
Proposition~\ref{prop:ellframes} proves the rational criterion.
Every completion gives infinitely many points by a local parameter
at $O$, so the same criterion gives local rank sixteen.
\end{proof}
\begin{corollary}\label{cor:quadratic}
Over every quadratic number field $K$, each elliptic curve $A/K$ satisfies $\rk_K
T_{A,12}=24$ exactly when $\operatorname{rank} A(K)>0$. In particular, fix an elliptic
curve $E/\Q$ of rank zero and the single rational tensor $T_{E,12}$. For every nonsquare
squarefree integer $d$,
\[
 \rk_{\Q(\sqrt d)} T_{E,12}=24
 \quad\Longleftrightarrow\quad
 \operatorname{rank}E^{(d)}(\Q)>0 ,
\]
where $E^{(d)}$ is its quadratic twist. The tensor has rank twenty-four over every
completion of every such field.
\end{corollary}
\begin{proof}
The quadratic torsion classification of Kenku--Momose and Kamienny \cite{kam,km} bounds
the order of a finite $A(K)$ by twenty-four. Order twenty-four forces $\Z/2\times\Z/12$,
whose sum is zero by the same cancellation. Proposition~\ref{prop:ellframes} and the local
argument give the assertions for $A$. For $A=E_K$, tensoring $E(K)$ with $\Q$ splits the
Galois involution into its $+1$ and $-1$ eigenspaces. The first has dimension
$\operatorname{rank} E(\Q)$ and the twist isomorphism identifies the second with
$E^{(d)}(\Q)\otimes\Q$. This gives the equivalence with every twist in the assertion.
\end{proof}
For a fixed rank-zero $E$, Corollary~\ref{cor:quadratic} identifies
the positive-rank question for quadratic twists associated with
Goldfeld's conjecture \cite{goldfeld} with a rank question for one
tensor. With the same ordering of discriminants, even the finite
counts agree at every cutoff.

\section{Recovering the maps}\label{sec:maps}
For complete embeddings of geometrically integral projective varieties, multiplication
also determines the polarized morphisms and their composition. Put $V_X=H^0(\mathcal L_X)$
and $W_X=\im\mu_X\subseteq H^0(\mathcal L_X^2)$, and use the same convention for $Y$. Call
the image of a subspace of $V_X$ basepoint-free if its evaluation generates $\mathcal L_X$
at every geometric point.
\begin{theorem}\label{thm:maps}
Assume the embeddings by $\mathcal L_X,\mathcal L_Y$ are very ample and
scheme-theoretically defined by quadrics. The $k$-morphisms $f:X\to Y$ with $f^*\mathcal
L_Y\simeq\mathcal L_X$ correspond to triples of linear maps
\[
 a,b:V_Y\longrightarrow V_X,\qquad c:W_Y\longrightarrow W_X,\qquad
                   \mu_X(a\otimes b)=c\mu_Y ,
\]
for which $a(V_Y)$ and $b(V_Y)$ are basepoint-free, modulo $(a,b,c)\mapsto(sa,tb,stc)$ for
$s,t\in k^\times$. Composition is ordinary composition of the three linear maps in the
pullback order. In particular factor-preserving isomorphism of the three-tensors recovers
isomorphism of the polarized varieties.
\end{theorem}
\begin{proof}
The maps $a,b$ define morphisms $f_a,f_b:X\to\PP(V_Y^*)$. Evaluating the displayed
identity at $x$ shows that the pair $(f_a(x),f_b(x))$ satisfies every linear equation of
$\im\mu_Y^*$ in the Segre embedding. This holds scheme-theoretically, by evaluating the
identity in local trivializations of $\mathcal L_X$. By Theorem~\ref{thm:frames} this
linear section is the diagonal copy of $Y$. Thus $f_a=f_b$ and the common morphism $f$
takes values in $Y$.

The two basepoint-free systems identify $f^*\mathcal L_Y$ with $\mathcal L_X$. Conversely,
pullback by such an $f$ and a chosen isomorphism of line bundles gives a triple, since
multiplying the pulled-back sections takes $W_Y$ into $W_X$. The two identifications of
line bundles differ by a scalar as $H^0(X,\OO_X)=k$. Surjectivity onto $W_Y$ determines
$c$ from $a,b$. This proves bijectivity, and composing pullbacks gives the composition
assertion. Invertible input maps are basepoint-free in both directions.
\end{proof}

\section{Density and higher embeddings}\label{sec:dense}
Fix any projective embedding $X\subset\PP^n_k$, with homogeneous coordinate ring $R$. For
each $h\ge1$ use the embedding by all forms of degree $h$ modulo those vanishing on $X$;
its nondegenerate ambient linear space is $\PP(R_h^*)$. Set
\[
             \mu_h:R_h\otimes R_h\longrightarrow R_{2h},\qquad m_h=\dim R_{2h}.
\]
For all sufficiently large $h$ its quadrics define the embedded $X$ scheme-theoretically.
Here is a direct verification. Choose $h$ at least the maximum degree of a finite set of
homogeneous generators of $I_X$. In the ambient degree-$h$ Veronese embedding of $\PP^n$,
the monomial-exchange quadrics generate its ideal: a product of degree-$h$ monomials can
be sorted by exchanges between pairs of factors, and products with the same total
multi-index reduce to the same ordered monomial list.

The degree-$h$ forms of $I_X$ cut out $X$ as an ideal sheaf on $\PP^n$. Indeed on each
affine coordinate chart, multiply each generator by a suitable power of that invertible
coordinate to give it degree $h$. These linear equations on the Veronese ambient space cut
it down to $\PP(R_h^*)$. The restrictions of the Veronese quadrics to this subspace
consequently define $X$ scheme-theoretically.
\begin{theorem}\label{thm:density}
For any field extension $K/k$ let $Z_K$ be the reduced Zariski closure of $X(K)$ in the
original embedding over $K$. For every sufficiently large $h$, the dimension of the span
of the $K$-rational rank-one matrix lines of $\im(\mu_h^*)_K$ is the value $H_{Z_K}(2h)$
of its homogeneous Hilbert function. In particular
\[
 \begin{aligned}
 X(K)\text{ is Zariski dense in }X_K
 &\quad\Longleftrightarrow\quad \rk_K\mu_h=m_h
                  \text{ for arbitrarily large }h\, .
 \end{aligned}
\]
In the dense case equality holds for every sufficiently large $h$. For a finite set $X(K)$
of size $N$, the dimension of the span is eventually $N$, including $N=0$.
\end{theorem}
\begin{proof}
By Theorem~\ref{thm:frames} the lines are evaluations at $X(K)$. Their annihilator
consists precisely of the forms of degree $2h$ vanishing on $Z_K$. Quotienting by this
space gives its coordinate ring in degree $2h$, proving the first assertion. If the
closure is proper, take a homogeneous form vanishing on it but nonzero on $X_K$.
Multiplication by powers of one nonzero coordinate on the integral $X_K$ produces such
forms in every sufficiently large degree.

Thus the span is proper for all sufficiently large $h$. In the dense case the annihilator
is zero in the coordinate ring of $X_K$. For a finite reduced set of $K$-points its
eventual Hilbert function is its degree, namely its cardinality.
\end{proof}
Already this family detects the dimension and degree of the Zariski closure of the
rational points: its Hilbert polynomial is determined by the values in large even degrees.
The scalar rank equality in the theorem uses only the condition that its evaluation space
fills the full dual. Recovering the whole Hilbert polynomial uses the span of the rational
rank-one matrices.

\section{Heights of the decompositions}
Return to $E/\Q$ and $T_{E,8}$. Let $\widehat h$ be the Néron--Tate height for $[O]$. Give
a sixteen-term decomposition the height $\sum_{i=1}^{16}\widehat h(P_i)$ under
Proposition~\ref{prop:ellframes}. The polarization $8[O]$ determines this normalization:
origins inducing the same bundle differ by a geometric eight-torsion translation, which
leaves the height unchanged. Let $N_E(B)$ count ordered decompositions of height at most
$B$. Fix the regulator convention in which the quadratic form on the free part is
$z^{\mathsf T}Gz$ and $\mathrm{Reg}(E)=\det G$.
\begin{theorem}\label{thm:height}
For $r=\operatorname{rank}E(\Q)>0$, with $t=|E(\Q)_{\mathrm{tors}}|$ and $v_j$ the
Euclidean volume of the unit ball in $\mathbb R^j$,
\[
 N_E(B)=\frac{t^{16}v_{16r}}{\mathrm{Reg}(E)^8}\, B^{8r}
                  +O_E\!\left(B^{(16r-1)/2}\right)\qquad (B\to\infty).
\]
For $r=0$, $N_E(B)=0$. In particular the exponent recovers every positive Mordell--Weil
rank and the leading coefficient recovers the regulator given $t$.
\end{theorem}
\begin{proof}
For $r>0$ the Néron--Tate lattice \cite{silverman} has covolume
$\sqrt{\det G}$. The sixteenfold product has covolume
$\mathrm{Reg}(E)^8$, and every lattice point has $t^{16}$ lifts.
A bounded fundamental domain gives a boundary shell of fixed width
at radius $\sqrt B$. Thus the error in the ball count is
$O_E(B^{(16r-1)/2})$. By Proposition~\ref{prop:ellframes} we remove
only diagonals and the zero-sum locus, each of free rank $15r$.
Their contribution is absorbed since $15r\le16r-1$.
Theorem~\ref{thm:elliptic} covers $r=0$.
\end{proof}

\section{Recovering all twist ranks from one tensor}
For a number field $L$, count the ordered length-$2d$
decompositions of $T_{E,d}$ over $L$ using the sum of the
absolute canonical heights of their points. Write $N_{L,d}(B)$
for the count and put
\[
 \gamma_d(L)=\lim_{B\to\infty}\frac{\log(1+N_{L,d}(B))}{d\log B}.
\]
\begin{theorem}\label{all:twistranks}
Fix any elliptic curve $E/\Q$ and any $d\ge4$. For every number
field $L$ one has $\gamma_d(L)=\operatorname{rank} E(L)$. In
particular the single rational tensor $T_{E,4}$ of format
$4\times4\times8$ determines the full rank of every quadratic twist
through
\[
 \operatorname{rank} E^{(a)}(\Q)
 =\gamma_4(\Q(\sqrt a))-\gamma_4(\Q)
 \qquad (a\in\Q^\times\setminus\Q^{\times2}).
\]
For $E=E_1$ the three tests
\[
 \rank_{K_n}T_1=4,\quad \rk_{K_n} T_{E_1,4}=8,
 \quad \gamma_4(K_n)>0
\]
are equivalent for every squarefree $n>1$.
\end{theorem}
\begin{proof}
For a finite group of points the count is bounded. Otherwise put
$r=\operatorname{rank} E(L)$ and $t=|E(L)_{\rm tors}|$.
The product lattice of Theorem~\ref{thm:height} now has $2d$
factors. The diagonal and zero-sum conditions each cost at least
$r$ free coordinates, so
\[
 N_{L,d}(B)=
 \frac{t^{2d}v_{2dr}}{\mathrm{Reg}(E/L)^d} B^{dr}
 +O_{E,L,d}(B^{dr-1/2}).
\]
This proves the limit. The eigenspace decomposition in the proof
of Corollary~\ref{cor:quadratic} gives the difference formula without
a rank assumption on $E$. For $E_1$ use the torsion calculation in
Theorem~\ref{ell:fixed} and Proposition~\ref{prop:ellframes}.
\end{proof}

\subsection{The complete distribution of the height exponents}
For nonsquare signed squarefree $a$ put
\[
 R_a=\gamma_4(\Q(\sqrt a))-\gamma_4(\Q).
\]
At every finite cutoff the histogram of the $R_a$ equals the entire
histogram of the corresponding algebraic twist ranks, with any
common ordering. The rank equality of \cite[Theorem~1.1]{StrongBSD}
identifies each $R_a$ with the order of vanishing of
$L(E^{(a)},s)$ at $1$.

\begin{theorem}[Goldfeld statistics of a fixed tensor]\label{arith:moments}
Average over nonsquare signed squarefree integers $a$ with
$0<|a|\le X$. The values $0$ and $1$ of $R_a$ each occur with density $1/2$.
For every fixed $t\in\R$ and every integer $j\ge1$,
\[
 \lim_{X\to\infty}\operatorname{Avg}_X e^{tR_a}=\frac{1+e^t}2,
 \qquad
 \lim_{X\to\infty}\operatorname{Avg}_X R_a^j=\frac12 .
\]
For $\operatorname{rank} E(\Q)=0$, the fixed tensor $T_{E,12}$ has
rank twenty-four over precisely a density-one-half set of these
quadratic fields and rank twenty-four at every place.
The same two moment formulas hold for the seven-entry exponent of
Corollary~\ref{pencil:all} on the imaginary quadratic fields, in
both orderings of Corollary~\ref{ell:fixed-density}.
\end{theorem}
\begin{proof}
Apply Theorem~\ref{all:twistranks} and the algebraic rank moment
formulas \cite[Corollary~1.3 and \S7]{MeanTwists}. Omitting $a=1$
does not affect the limits. In particular the average of
$R_a(R_a-1)$ tends to zero. This bounds both the frequency and
the first-moment contribution of $R_a\ge2$. The first moment gives
the two densities. Corollary~\ref{cor:quadratic} tests $R_a>0$.

For $E_1$ both signs give $E_n$ with $n=|a|$, proving the
radicand assertion. Changing to absolute discriminant still gives
density zero to ranks at least two, and the relative weights
of rank zero and positive rank are given by
Corollary~\ref{ell:fixed-density}. The contributions of higher ranks
to either moment tend to zero by Cauchy--Schwarz, since the
second moments of the displayed functions are bounded in the
radicand ordering and $n\le|\operatorname{disc}K_n|\le4n$.
\end{proof}

\subsection{Tate--Shafarevich orders from anti-invariant decompositions}
Write $A=E^{(a)}$, $K=\Q(\sqrt a)$, $\sigma\ne1$ in
$\operatorname{Gal}(K/\Q)$, and $r=R_a$.
Let $N^-_a(B)$ count the ordered eight-term decompositions of
$T_{E,4}$ of height at most $B$ for which every evaluation point
satisfies $\sigma P_i=-P_i$. Among the ordered eight-tuples of
anti-invariant torsion points let $b_a$ count those with a repeated
point or sum zero. Put
\[
 C_a=\lim_{B\to\infty}\frac{N^-_a(B)+b_a}{B^{4r}},\qquad
 \Lambda(A)=\frac{L^{(r)}(A,1)}
 {r!\,\Omega_A\prod_p c_p(A)} ,
\]
where $\Omega_A$ integrates the absolute minimal differential over
all real components and $c_p$ are the Tamagawa numbers. Set $v_0=1$.

\begin{theorem}[The leading coefficient]\label{arith:sha}
For the Tate--Shafarevich group of every such twist,
\[
 \#\mathrm{Sha}(A/\Q)
       =2^{-r}\Lambda(A)\left(\frac{C_a}{v_{8r}}\right)^{1/4}.
\]
For $E=E_1$ and $a=-n$ with $n>1$ squarefree, we have $A=E_n$
and $K=K_n$. Let $D^-_n(B)$ count the ordered
four-term decompositions of $T_1$ of height at most $B$ for which
all six vertices satisfy $\sigma P=-P$. Then
\[
 \#\mathrm{Sha}(E_n/\Q)
   =\frac{3^{r/2}\Lambda(E_n)}{2^r v_{2r}}
       \lim_{B\to\infty}\frac{D^-_n(B)+16}{B^r}.
\]
\end{theorem}
\begin{proof}
The twist isomorphism identifies $A(\Q)$ isometrically with the
anti-invariant subgroup of $E(K)$ for the absolute height of $[O]$.
Write $u=|A(\Q)_{\rm tors}|$ and $G$ for its free height matrix.
Proposition~\ref{prop:ellframes} and the lattice calculation of
Theorem~\ref{all:twistranks} give
\[
 C_a=v_{8r}\frac{u^8}{(\det G)^4}.
\]
For rank zero the correction $b_a$ restores exactly the excluded
tuples. In positive rank it contributes zero to the limit.

For $E_1$ the marked point $W$ is anti-invariant since it has
order two. Thus requiring anti-invariance of all vertices amounts
to imposing it on the two free points in
Theorem~\ref{pencil:parameter}. The torsion order is four by the
proof of Theorem~\ref{ell:fixed}. Theorem~\ref{pencil:height} gives
the second limit as $16v_{2r}/(3^{r/2}\det G)$, also in rank zero
when no four-term decomposition exists.

The regulator in \cite[Theorem~1.1]{StrongBSD} uses the height of
$2[O]$, hence equals $2^r\det G$. Its leading coefficient formula
is $\Lambda(A)=2^r\det G\cdot\#\mathrm{Sha}(A/\Q)/u^2$.
Substituting proves both identities.
\end{proof}

\begin{corollary}[A single height in rank one]\label{heights:sha}
For every squarefree $n>1$ with $\operatorname{rank} E_n(\Q)=1$,
\[
                  \#\mathrm{Sha}(E_n/\Q)=
                         \frac{16\Lambda(E_n)}{H_n^-}.
\]
If $n$ has a prime factor congruent to $3$ or $5$ modulo eight,
the unrestricted first height $H_n$ gives the same formula.
\end{corollary}
\begin{proof}
With the normalization just computed, $2\det G=H_n^-$ by
Corollary~\ref{heights:norm} and $u=4$. Substitute in the
leading coefficient identity. In the stated residue classes
the two height functions have the same first value.
\end{proof}

\begin{proposition}[A mean square bound for the first height]\label{heights:sieve}
For every $\varepsilon>0$, summing over squarefree $1<n\le X$
of rank one, we have
\[
 \sum_n\frac{1}{n}\left(H_n^-\,
          \#\mathrm{Sha}(E_n/\Q)\prod_p c_p(E_n)\right)^2
             \ll_\varepsilon X^{1+\varepsilon}.
\]
In particular $H_n\le H_n^-\le n^{1/2+\varepsilon}$ outside
a set of relative density zero among rank-one inputs.
\end{proposition}
\begin{proof}
The real period is bounded below by a constant times $n^{-1/2}$
by scaling $x,y$ by $n,n^{3/2}$ in the displayed integral model.
Passing to a minimal differential can only increase that period.
By Corollary~\ref{heights:sha} it suffices to bound the second
moment of $L'(E_n,1)$ by $O_\varepsilon(X^{1+\varepsilon})$.

Write $a_n(m)$ for the Dirichlet coefficients and
$Y_n=\sqrt{\operatorname{cond}(E_n)}/(2\pi)\ll n$.
Indeed the odd primes dividing $n$ have tame conductor exponent
two, since inertia acts by a ramified quadratic scalar on the
unramified representation of $E_1$. At two there are only finitely
many local square classes. The sign is negative in rank one by
\cite[Theorem~1.1]{StrongBSD}. Splitting the Mellin integral
of the weight-two newform at the symmetry point gives
\[
 L'(E_n,1)=2\sum_{m\ge1}\frac{a_n(m)}m
                    \int_m^\infty e^{-u/Y_n}\frac{du}{u}.
\]
Indeed in the variable scaled by $Y_n$ the two halves give the
factor $2\log t$ on $t\ge1$, and integration by parts gives this
kernel.

Put $S_n(u)=\sum_{m\le u}a_n(m)/m$. We claim
\[
     \left(\sum_n|S_n(u)|^2\right)^{1/2}
       \ll_\delta (X+u)^{1/2}(Xu)^\delta\qquad(u\ge1).
\]
Write $n=2^a v$ with $a\in\{0,1\}$ and $m=2^j h^2b$ with
$h,b$ odd and $b$ squarefree. For fixed $a,j,h$ the odd part
of $a_n(m)$ is
\[
 a_1(h^2b)\,\mathbf1_{(n,h)=1}
             \left(\frac{2^a}{b}\right)\left(\frac{v}{b}\right).
\]
The factor $a_n(2^j)/2^j$ is $O((j+1)2^{-j/2})$. Apply
Heath-Brown's quadratic large sieve \cite[Theorem~1]{HBsieve}
to the odd squarefree variables $v,b$, with
$b\le u/(2^jh^2)$. By the divisor bound for normalized newform
coefficients, the sum of squared coefficient weights
$|a_1(h^2b)/(h^2b)|^2$ is $\ll_\eta u^\eta/h^2$ for every
$\eta>0$. Sum the resulting norms over $j,h$ and absorb the
harmonic sum into $(Xu)^\delta$.

Minkowski's inequality now bounds the norm of the derivatives by
\[
 \ll_\delta \int_1^\infty e^{-u/(CX)}
              (X+u)^{1/2}(Xu)^\delta\,\frac{du}{u}
 \ll_\varepsilon X^{1/2+\varepsilon/2}
\]
for sufficiently small $\delta$. The assertion on density follows
by applying the moment bound with a smaller exponent on dyadic
intervals and using Theorem~\ref{arith:moments}.
\end{proof}

\par\Needspace{8\baselineskip}
\begin{question}[Unbounded growth for seven entries]\label{q:ranks}
Are the exponents
\[
  \lim_{X\to\infty}\frac{\log(1+D(K_n,X))}{\log X}
       \qquad(n>1\text{ squarefree})
\]
unbounded for the single tensor $T_1$? By
Corollary~\ref{pencil:all} this is precisely unboundedness of
the Mordell--Weil ranks of the congruent-number curves.
Theorem~\ref{arith:moments} determines every fixed exponential
moment in the limit. It still permits large ranks on sparse
subfamilies.
\end{question}

\end{document}